\documentclass[11pt]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=1\fi
\usepackage[letterpaper,hmargin=1.05in,vmargin=1in,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,xcolor}
\usepackage[round,authoryear]{natbib}
\usepackage{hyperref,bookmark}
\definecolor{ink}{HTML}{163854}
\definecolor{sea}{HTML}{006859}
\hypersetup{pdftitle={Entropy inequalities with a laminar left side},
pdfauthor={Joshua Nunley},colorlinks=true,citecolor=sea,linkcolor=ink,urlcolor=sea}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\1}{\mathbf 1}
\newcommand{\Pp}{\mathbb P}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\given}{\mid}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\loss}{L}
\allowdisplaybreaks[1]
\begin{document}
\title{Entropy inequalities with a laminar left side}
\author{Joshua Nunley}
\date{December 2026}
\maketitle
\begin{abstract}
When does one weighted sum of joint entropies dominate another for every finite law? If the sets on the left are disjoint or nested, we give an exact fractional cover test. Every failure has a linear counterexample over any finite field larger than the number of terms on the right. For balanced inequalities the test also permits sets missing a single site on the left, and gives the same answer for conditional quantum entropies. We apply it to the dependence exposed by partitions of an incidence table. We find the sharp constant. For positive column weights below the transition we characterize the classical equality laws whenever each column misses a row. Even on tables with three sites in each row and column, the unrestricted constant has a closed formula while deciding whether a single repeated bit attains it is NP-complete.
\end{abstract}
\section{How much dependence does a partition expose?}

Put a random variable at each occupied cell of a table. For a partition $P$ of the sites $V$, write
\[
  \loss_P=\sum_{A\in P} h(A)-h(V), \qquad h(A)=H(X_A).
\]
This is the relative entropy from the joint law to the product of its block marginals, with the same logarithm base throughout. Suppose we know the loss for the column partition $C$ and for each partition $I_i$ isolating a single site $i$. How much loss must we see in these tests if the rows $R$ are dependent?

Consider the six occupied cells below. Each entry names the column of its site.
\[
\begin{array}{c|ccc}
    & a&b&c\\ \hline
  1 & a & b &\\
  2 &   & b & c\\
  3 & a &   & c
\end{array}
\qquad\qquad
  \frac{\loss_C+\sum_i\loss_{I_i}}7\ \ge\ \frac14\,\loss_R .
\]
The constant is sharp. Give columns $a,b$ independent fair bits and give column $c$ their sum modulo two. Repeat each value down its column. All seven losses on the left equal one bit. The whole table has entropy two and every row has entropy two, so $\loss_R=4$. A single fair bit repeated on any subset of sites suggests the larger constant $2/7$. Section~\ref{sec:example} gives both lower bounds.

The distinction persists for large tables. In Section~\ref{sec:regular} we compute the sharp constant for a regular table and an arbitrary nonnegative column weight. Section~\ref{sec:equality} identifies all finite classical equality laws in the interior of the first regime when every column misses a row. Section~\ref{sec:hard} shows that restricting the tests to repeated bits can make the decision problem computationally harder. We first consider general weighted comparisons.

\subsection{The criterion}

Let $V$ be finite, $|V|\ge 2$. A normalized submodular function $h$ on $V$ has $h(\varnothing)=0$ and
\[
 h(A)+h(B)\ \ge\ h(A\cup B)+h(A\cap B).
\]
If also increasing in the sense of inclusion, we call it a polymatroid. Given finite lists $\cA,\cB$ of nonempty subsets with nonnegative real weights $a_A,b_B$, consider
\begin{equation}\label{eq:comp}
             \sum_{A\in\cA}a_A h(A)\ \ge\ \sum_{B\in\cB}b_B h(B).
\end{equation}
Repeated terms are allowed. Call $\cA$ the paying sets and $\cB$ the demands. A family is \emph{laminar} if each pair is disjoint or one contains the other. A comparison is \emph{balanced} if $\sum_{A\ni i}a_A=\sum_{B\ni i} b_B$ for each $i$. Comparisons of sums of partition losses are balanced after expansion.

Use one of two rules to obtain sets $A^+$.
\begin{enumerate}
\item In the ordinary case, put $A^+=A$.
\item In the balanced case, require balance and replace each paying set $V\setminus\{i\}$ by $V$. Leave every other paying set unchanged. The demands never change.
\end{enumerate}
One may first cancel common terms and remove zero coefficients. A \emph{payment} is an array of real numbers satisfying
\begin{equation}\label{eq:cover}
 x_{AB}\ge0,\qquad \sum_B x_{AB}\le a_A,\qquad
 \sum_{A:\,i\in A^+} x_{AB}\ge b_B \quad(B\in\cB,\ i\in B).
\end{equation}
The payment from $A$ to $B$ counts at every site of $A^+\cap B$ simultaneously.

\begin{theorem}\label{thm:cover}
Suppose the sets $A^+$ are laminar. Fix any finite field $K$ with $|K|>|\cB|$. The following statements are equivalent.
\begin{enumerate}
\item A payment exists.
\item The original inequality \eqref{eq:comp} holds for every polymatroid.
\item It holds for all joint entropy functions of finite random variables.
\item It holds when each site observes a tuple of linear forms on one uniform vector over $K$, with unrestricted finite dimensions.
\end{enumerate}
In the balanced case these are also equivalent to validity for all normalized submodular functions, for finite-dimensional quantum entropies, or for quantum entropies conditional on a common finite-dimensional system.
\end{theorem}

For rational data given by explicit lists, \eqref{eq:cover} is a polynomial-time decision test. One may optimize a coefficient in the same linear program when the weights are affine in that coefficient and the hypotheses hold on the specified range. Every characteristic is available by finite extension, or by treating extension-field coordinates as tuples over the prime field. We bound the field size needed for the test, without a polynomial bound on the lengths of the observed tuples.

\subsection{Related comparisons}

The implication from payments uses the fractional form of Shearer's inequality \citep{MT}. For a general paying family, a failed payment already yields a counterexample among maxima of nonnegative modular functions, also called XOS functions. This follows from the separating prices below and is closely related to fractional-cover extensions \citep[Lemma 4 of the preprint]{BK}. Such a maximum need not be submodular. We use laminarity to replace it by a linear rank function with the required bounds on both lists. Direct sums and truncations are classical for laminar matroids \citep[Theorem 1.5]{FO}. Only the demanded spaces need protection in our finite-field construction.

The opposite restriction, allowing only singletons and $V$ on the right, has a useful earlier solution. A polymatroid admits a pointwise minorant that agrees on singletons and $V$ and is a nonnegative combination of
\[
                 h_S(A)=\1_{\{S\cap A\ne\varnothing\}}.
\]
See \citet[Lemma 3.10]{AK} and \citet[Theorem 11]{H}. Each nonzero $h_S$ comes from one repeated bit in base two. In particular, tests against the loss of the singleton partition reduce to such bits. The row target above changes this conclusion. \citet[Theorems 2 and 4]{H} proves hardness results for validity over nonnegative combinations of these functions, called normal polymatroids. We exhibit this hardness within a family where unrestricted entropy validity admits an explicit formula. Our restriction concerns sets on the left, with arbitrary sets allowed on the right.

\section{From a failed cover to a finite linear law}\label{sec:proof}

\subsection{Sufficiency}

In the ordinary case take $g=h$ for a polymatroid $h$. In the balanced case take a normalized submodular $h$, possibly nonmonotone, and put
\begin{equation}\label{eq:tight}
 p_i=h(V)-h(V\setminus\{i\}), \qquad
 g(S)=h(S)-\sum_{i\in S}p_i.
\end{equation}
The last increment $p_i$ is the smallest possible increment of site $i$ by submodularity. Thus $g$ is a polymatroid. The subtracted modular function cancels in \eqref{eq:comp} by balance, and $g(V\setminus\{i\})=g(V)$ justifies promotion.

For a demand $B$, order its sites and write $g(B)$ as the sum of successive increments $u_i\ge0$. For any $T$, the increments at sites of $B\cap T$ sum to at most $g(B\cap T)\le g(T)$, by comparing with the order restricted to those sites. Hence a payment gives
\[
 b_B g(B)\ \le\ \sum_A x_{AB}\sum_{i\in A^+\cap B}u_i
          \ \le\ \sum_A x_{AB} g(A^+).
\]
Sum over $B$ and use the row budgets. This direction works for any paying family.

Classical entropy is a polymatroid. In a finite quantum system the function $h(S)=H(X_S Q)-H(Q)$ is normalized and submodular by strong subadditivity \citep{LR}. Taking $Q$ trivial gives the unconditional case. Classical laws are diagonal states, so the linear counterexamples below suffice in all the asserted cases.

\subsection{Separation and rounding}

If \eqref{eq:cover} fails, there are nonnegative real $c_A,z_{Bi}$ with
\begin{equation}\label{eq:dual}
 \sum_{i\in A^+} z_{Bi}\le c_A\quad(A,B),\qquad
 \sum_A a_Ac_A < \sum_B b_B\sum_{i\in B}z_{Bi}.
\end{equation}
Indeed, map the nonnegative arrays satisfying the row budgets to their receipts $y_{Bi}=\sum_{A:\,i\in A^+}x_{AB}$ for all $B,i$. This compact convex image misses the closed convex set $y_{Bi}\ge b_B\1_{\{i\in B\}}$. Strict separation gives a linear functional with smaller values on the image. Its coefficients $z_{Bi}$ are nonnegative since each coordinate on the latter set can increase arbitrarily. Its maximum on the image is $\sum_A a_A c_A$ for $c_A=\max_B\sum_{i\in A^+}z_{Bi}$, by assigning each entire budget to a maximizing demand. A failed cover has at least one demand. This proves \eqref{eq:dual}. In particular $S\mapsto\max_B\sum_{i\in S} z_{Bi}$ violates \eqref{eq:comp}, since $A\subseteq A^+$.

We may take all $c_A,z_{Bi}$ integral, even for real $a_A,b_B$. Multiply the prices by a large positive integer $N$, round every entry up and add $|A^+|$ to the rounded cost of $A$. The first constraints still hold. The possible loss in the strict inequality relative to the scaled gap is at most $\sum_A a_A(1+|A^+|)$, independent of $N$.

\subsection{Simultaneous interpolation}

\begin{lemma}\label{lem:interp}
Let $A^+$ be laminar and $z_{Bi},c_A$ nonnegative integers satisfying the first constraints of \eqref{eq:dual}. Over a finite field $K$ with $|K|>|\cB|$ there are subspaces $W_i$ of a common finite-dimensional space such that, writing $r(S)=\dim\sum_{i\in S} W_i$,
\[
 r(A^+)\le c_A\quad(A\in\cA),\qquad
 r(B)\ge \sum_{i\in B}z_{Bi}\quad(B\in\cB).
\]
\end{lemma}

\begin{proof}
If there are no demands take zero spaces. Add $V$ and all singletons to the family and merge duplicate nodes. Ordered by inclusion, the resulting tree has children partitioning each nonsingleton node. Refine nodes of degree above two by grouping children in a binary tree. For a node $S$ write
\[
 m_B(S)=\sum_{i\in B\cap S} z_{Bi},
 \qquad M(S)=\max_B m_B(S).
\]
At $S$ we construct subspaces for the sites in $S$ in ambient dimension at most $M(S)$. The span of the sites of $B\cap S$ must have dimension at least $m_B(S)$ for every $B$. Every descendant $T$ must still span at most $M(T)$ dimensions.

At a leaf give that site the whole space of dimension $M(S)$. At an internal node take the direct sum of the two constructions. The lower bounds add, and the descendant bounds persist. If the current dimension $n$ exceeds $M(S)$, choose a nonzero vector outside every proper demand span at this node. Each proper span contains at most $|K|^{n-1}$ vectors. Their union has fewer than $|K|^n$ elements, and if the list is empty any nonzero vector works. Quotient by the line through the chosen vector. Every proper demand span maps injectively. A full demand span drops to dimension $n-1\ge M(S)$, and no descendant rank increases. Repeat until the desired dimension is reached. At the root we have all the lower bounds, and $M(A^+)\le c_A$ proves the upper bounds.
\end{proof}

Choose bases for the $W_i$ at the root and interpret the basis vectors as linear forms on the dual space. A uniform input gives a uniform distribution on each joint image, since every nonempty fiber is a coset of the kernel. Thus $h(S)=r(S)\log |K|$. Substituting in \eqref{eq:dual} gives a strict violation of \eqref{eq:comp} because $r(A)\le r(A^+)$. This proves Theorem~\ref{thm:cover}.

\lead{Equal pairs.}
The balanced conclusion is unchanged if one tests only a particular type of classical law. Let $F$ be a linear map on a finite product of vector spaces. Sample a uniform ordered pair $(x,x')$ with $F(x)=F(x')$, and let site $i$ observe $(x_i,x_i')$. To recover any linear witness above, take the product to be the product of its output spaces and take $F$ to be the quotient by the joint image. Then $x'=x+u$ with $x$ uniform and $u$ independently uniform on that image. The entropy of sites $S$ is $h(S)$ plus the modular term $H(x_S)$, which cancels. These maps have equal-size fibers.

\subsection{Certificates and the limit of the criterion}

For rational weights, a feasible payment has a polynomial-bit rational certificate. On failure, impose a gap of at least one in \eqref{eq:dual} by scaling. The same rational linear programming bound applies. Clearing denominators then gives polynomial-bit integers. Here the bit bound follows, for instance, by choosing a basic feasible solution of each nonnegative system with slacks and applying the determinant bound to the active constraints. Polynomial-time solvability uses the usual rational linear programming theorem.

A short negative certificate can alternatively specify just node capacities $c_S$. Give missing nodes a common capacity $1+\sum_{B,i}z_{Bi}$ in the construction from \eqref{eq:dual}. For any query $T$ compute the rank at a leaf $i$ as $c_{\{i\}}\1_{\{i\in T\}}$, and at each parent take the smaller of its capacity and the sum of the child ranks. Duplicate bounds use their minimum. The root value is at most $c_S$ on each paying node $S$ and at least $m_B(V)$ on each demand $B$ by induction. Check the violation on the original sets directly. These computed ranks are simultaneously linear on the query list by the same quotient proof, now protecting all listed queries and using a field larger than their number. Thus the verifier needs no expanded matrices. The smaller field bound in Theorem~\ref{thm:cover} follows by protecting just the demands.

\lead{Which families admit this test for all weights?}
Laminarity after the chosen rule is necessary as well as sufficient when testing all comparisons supported on the family, allowing unused sets. Take any two surviving crossing sets $A,D$, give them unit weight and demand their union and intersection at unit weight. This balanced inequality is submodularity itself. The sites in the two differences force both entire budgets to the union, leaving the intersection uncovered. This obstruction concerns the payment test only. It gives no hardness claim for more general left sides.

\section{Sharp comparison for incidence tables}

\subsection{Six sites}\label{sec:example}

Return to the opening table. Multiply the proposed comparison by $28$ and expand the losses. On the left we have weight $4$ on each column, each site and each set missing one site, and weight $7$ on $V$. On the right we need weight $7$ on each row and $28$ on $V$. Promotion gives a total of $31$ on $V$ on the left. Spend $28$ there directly and one on each row. Each column pays two to each of its two incident rows. Each site pays four to its own row. This covers each demanded site in a row to level $1+2+4=7$.

For a fair bit on a nonempty subset $S$, the loss of a partition is the number of blocks hit by $S$ minus one. To get a positive denominator, $S$ must hit at least two rows. If it hits two, the singleton splits alone cost at least two against $\loss_R=1$. If it hits three, at least three sites and two columns are hit, costing at least four against $\loss_R=2$. Taking one entire column realizes the first lower bound, so the best normalized price on repeated bits is $2/7$. Positive sums cannot decrease that ratio. The linear law on page one gives $1/4$.

\subsection{The formula}\label{sec:regular}

Let there be $k\ge2$ rows, each with $r\ge1$ sites, and let each column meet $d\ge2$ distinct rows. Each occupied cell contains one site and empty columns are omitted. In particular $d\le k$ and there are $kr/d$ columns. Write $C(i)$ for the column of site $i$.

\begin{theorem}\label{thm:regular}
For $t\ge0$, the largest $q$ such that
\begin{equation}\label{eq:reg}
               \sum_i\loss_{I_i}+t\loss_C\ \ge\ q\loss_R
\end{equation}
for every finite joint law is
\begin{equation}\label{eq:price}
 q(t)=\min\left\{\frac{k+t(k/d-1)}{k-1},\,\frac{d}{d-1}\right\}.
\end{equation}
The same value works for every normalized submodular function and is attained by a finite linear law with $\loss_R>0$ in any prescribed characteristic.
\end{theorem}

\begin{proof}
Use $g$ from \eqref{eq:tight}. Put
\[
 U=\sum_i g(\{i\}),\quad H_*=g(V),\quad
 F=\sum_{A\in R}g(A),\qquad G=\sum_{D\in C}g(D).
\]
Then $\sum_i\loss_{I_i}=U$, $\loss_C=G-H_*$ and $\loss_R=F-H_*$. We have
\[
     U\ge F,\qquad dG\ge U,\qquad kH_*\ge F,\qquad G\ge H_* .
\]
These follow respectively by subadditivity on rows, monotonicity inside columns, monotonicity of each row and subadditivity on columns.

For $0\le t\le t_*=d/(d-1)$ put $q=[k+t(k/d-1)]/(k-1)$. The difference between the two sides of \eqref{eq:reg} is exactly
\begin{equation}\label{eq:slack}
       (1+t/d)(U-F)+\frac td(dG-U)+\frac{q-t}{k}(kH_*-F).
\end{equation}
The last coefficient is nonnegative and vanishes at $t_*$. For $t>t_*$ keep $q=q(t_*)=t_*$ and add $(t-t_*)(G-H_*)$ to the difference at $t_*$. This proves the lower bound.

For the first branch choose distinct field elements indexed by the columns. Take a uniform polynomial of degree less than $r$, and put its value at each element down the corresponding column. Every row determines the polynomial by interpolation. Each individual value is uniform and repeated elsewhere. In field units the three losses $U$, $\loss_C$ and $\loss_R$ are $kr$, $kr/d-r$ and $(k-1)r$. For the second branch put a single uniform symbol on an entire column and constants elsewhere. These losses are $d,0,d-1$. Both constructions use finite fields, enlarged if needed.
\end{proof}

For the opening table $k=3$, $r=d=2$ and $t=1$. Formula~\eqref{eq:price} gives $7/4$ before division by the seven tests. The formula depends only on $k,d,t$. The possibility of attaining it with a single repeated bit also depends on the incidences.

\section{What do the sites share at equality?}\label{sec:equality}

In the interior of the first regime, equality in \eqref{eq:slack} forces
\begin{equation}\label{eq:eq}
 g(D)=g(\{i\})\quad(i\in D\in C),\qquad
 g(A)=H_*=\sum_{i\in A}g(\{i\})\quad(A\in R).
\end{equation}
Indeed each of the three gaps is a sum of nonnegative terms, and each coefficient is positive. The converse follows from the same identity. For a classical entropy law we can describe the variables themselves.

\begin{theorem}\label{thm:structure}
Suppose $0<t<t_*$ and $d<k$. A finite classical law gives equality in \eqref{eq:reg} at $q=q(t)$ if and only if it admits finite random variables $Y_D$, one per column, with the following properties, all understood almost surely.
\begin{enumerate}
\item For every site $i$, its own observation $X_i$ determines $Y_{C(i)}$.
\item Given the whole tuple $Y$, the observations are independent. The conditional law of $X_i$ depends only on $Y_{C(i)}$.
\item For every row, the variables $Y_D$ in its incident columns are mutually independent and together determine all of $Y$.
\end{enumerate}
\end{theorem}

\begin{proof}
Assume equality. For $i$ let $\pi_i$ be the random probability vector giving the conditional law of $X_i$ given all other observations. For any $T\subseteq V\setminus\{i\}$, equality $g(T\cup\{i\})=g(T)$ says
\[
       H(X_i\given X_T)=p_i=H(X_i\given X_{V\setminus\{i\}}).
\]
The difference is conditional mutual information. Thus $\pi_i$ is the conditional law given $X_T$ already. We give the common-function argument explicitly, in the spirit of the double Markov property \citep[Lemma 1]{KR}.

Fix a column $D$. For $i\in D$, the equality applies to $T=\{j\}$ for every other $j\in D$ by \eqref{eq:eq} and monotonicity. Since $d<k$, there is also a row $A$ missing $D$. The same equality applies to $T=A$. Thus every $\pi_i$ in this column can be read from $X_A$, and from any other single observation in $D$.

To recover $\pi_i$ from $X_i$ itself, choose $j\ne i$ in $D$. Write $\pi_i=f_{ij}(X_j)$. Conditional on $X_A$, the vector $\pi_i$ is fixed and $X_j$ has distribution $\pi_j$. Hence $f_{ij}$ takes the same value $\pi_i$ on the support of $\pi_j$. Reading $\pi_j$ from $X_i$ and evaluating $f_{ij}$ at the first element of its support recovers $\pi_i$. This argument allows arbitrary zeros in the joint mass function.

Put $Y_D=(\pi_i:i\in D)$. Each site of $D$ determines the entire vector. Moreover $Y$ can be read without any one site, since $d\ge2$. Consequently the conditional law of $X_i$ given $Y$ and all other sites is still $\pi_i$, now a function of $Y_D$ alone. Conditional expectation and the chain rule for probabilities give the stated product law.

For any $S$ let $C[S]$ be the set of columns meeting $S$. The first two properties give
\begin{equation}\label{eq:latent}
 H(X_S)=H(Y_{C[S]})+\sum_{i\in S}H(X_i\given Y_{C(i)}),
 \qquad H(X_i\given Y_{C(i)})=p_i.
\end{equation}
Indeed the column variables present in $S$ are functions of $X_S$, and the conditional product law on $S$ depends only on these columns. Thus $g(S)=H(Y_{C[S]})$. In \eqref{eq:eq}, the row identities now say precisely that the row's column variables are independent and determine all of $Y$.

Conversely, under the three properties $Y$ is still determined by all sites except any one, so \eqref{eq:latent} holds. The third property yields the row identities and the first two give the column identities. This proves equality.
\end{proof}

The missing row matters. For $k=d=2$, one column with two dependent binary observations of full joint support gives equality. No nonconstant deterministic common variable exists in this example.

\lead{The six-site equality laws.}
In the opening example the three column variables are pairwise independent, and any two determine the third. This is the familiar uniform rank-two triple \citep{ZY,CCB}. On the positive supports write $Y_c=f(Y_a,Y_b)$. Every pair of inputs occurs. Each row and column of $f$ is a bijection onto the third support by independence and recoverability in the other two directions. Thus all three supports have the same size and $f$ is a Latin square. At $f(u,v)=w$, conditioning first on $Y_a=u$ and then on $Y_b=v$ gives
\[
             \Pp(Y_c=w)=\Pp(Y_b=v)=\Pp(Y_a=u).
\]
All three marginals are uniform. Every such square with independent uniform inputs works, including the one-symbol case. Theorem~\ref{thm:structure} describes exactly which extra site randomness is allowed.

\section{When does one repeated bit suffice?}\label{sec:hard}

\begin{proposition}\label{prop:bit}
Suppose $0<t<t_*$ and $d<k$. Some repeated bit with $\loss_R>0$ attains \eqref{eq:price} if and only if a subcollection of the columns covers every row exactly once.
\end{proposition}

\begin{proof}
Let $S$ be the set carrying the bit. It hits at least two rows, so all the $p_i$ in \eqref{eq:tight} vanish. In bits $H_*=1$, $U=|S|$, and $F,G$ count hit rows and columns. By \eqref{eq:slack} equality requires $F=k$, $U=F$ and $dG=U$. Hence each row has one selected site and every hit column is entirely selected. Conversely, choose all sites of the columns of an exact cover. All three gaps vanish and the row loss is $k-1$.
\end{proof}

A nonnegative sum of repeated-bit functions with positive row loss can attain the same value only if some summand of positive row loss does, because each term has nonnegative slack.

\begin{theorem}\label{thm:hard}
On explicitly given incidence tables with $k>3$ and $r=d=3$, at column weight $t=1$,
\begin{enumerate}
\item deciding if a repeated bit of positive row loss attains the unrestricted optimum is NP-complete,
\item for rational input $q$, deciding validity of \eqref{eq:reg} on all repeated bits is coNP-complete, and the same holds on normal polymatroids.
\end{enumerate}
On these tables validity for arbitrary finite entropy laws reduces to the comparison $q\le (4k-3)/(3(k-1))$.
\end{theorem}

\begin{proof}
Use restricted exact cover by triples \citep[Appendix A, Theorem A.1]{G}. The elements are the rows, the triples are the columns and membership specifies the sites. Every element is in three triples. One may omit bounded instances or take two disjoint copies to ensure $k>3$. The incidence table has the required degrees, and $0<1<3/2$. Proposition~\ref{prop:bit} gives the reduction for the first claim, with the chosen columns as a polynomial certificate.

Write $q_0=(4k-3)/(3(k-1))$ for the value from Theorem~\ref{thm:regular}. On a bit with positive row loss the ratio is a quotient of integers with denominator at most $k-1$. If greater than $q_0$, it exceeds $q_0$ by at least $1/(3(k-1)^2)$ by cross multiplication. Set
\[
              q=q_0+\frac{1}{6(k-1)^2}.
\]
Then some bit violates \eqref{eq:reg} precisely when an exact cover exists. Zero row loss cannot give a violation. A subset carrying a violating bit is a polynomial certificate for failure on either class, proving the second claim.
\end{proof}

\lead{Scope of the hardness result.}
The general hardness for normal polymatroids is due to \citet{H}. In particular, the three-color reduction in his equation (8) already has a laminar left side after expanding conditionals, with only singletons and the full set there. His Example 3 shows a gap from unrestricted entropy. The reduction above puts the gap and hardness inside balanced comparisons of partition losses. Here the right sets are themselves laminar, and the left sets are laminar after promotion. The hard question is whether a simple law suffices at the sharp constant, even with these degree restrictions.

\section{Verification and contributions}

The companion for this paper is \href{https://github.com/joshnunley/laminar-entropy/tree/v2.0.0}{\texttt{laminar-entropy}, version 2.0.0}. Its proof map lists the Lean statement behind each result and gives a replay command. The proofs use only Lean's three standard axioms and assume no result of another paper.

\lead{Comparison.}
Lean proves Theorem~\ref{thm:cover} in all its cases, including quantum entropies with a common conditioning system. Strong subadditivity is derived there from the spectral theorem for Hermitian matrices. Lean also proves Lemma~\ref{lem:interp}, the passage to tuples of forms over any finite field, the test by equal pairs, the counterexample among maxima of modular functions, the need for laminarity and the minorant lemma cited among the related comparisons.

\lead{Certificates.}
The bit bounds of Section~\ref{sec:proof} have an explicit form. Let the weights be integers between $0$ and $W$, where $W\ge1$. If a payment exists, there is one with entries $n_{AB}/m$ for integers $n_{AB}\ge0$ and $m\ge1$, all at most $N!\,W^N$ with $N=|\cA|+|\cB|\,|V|$. If none exists, the integers $c_A,z_{Bi}$ in \eqref{eq:dual} can be chosen at most $N!\,W^N$ with $N=|\cA|\,|\cB|+1$. Clearing denominators reduces rational weights to this case. The capacity recursion is also proved.

\lead{Tables.}
Theorem~\ref{thm:regular} is proved with attainment by a linear law over every finite field, using the two constructions in the text. Theorem~\ref{thm:structure} is proved in both directions. The proofs also cover the constants $1/4$ and $2/7$, the Latin squares and the example with $k=d=2$.

\lead{Complexity.}
Lean proves Proposition~\ref{prop:bit} and the equivalences behind Theorem~\ref{thm:hard}. An instance of restricted exact cover by triples has a solution exactly when, on the table built from two disjoint copies, some repeated bit of positive row loss attains the unrestricted optimum. This holds exactly when the comparison at the stated rational threshold fails on some repeated bit, or equivalently on some normal polymatroid. Running times are not formalized. Membership in NP and coNP, the cited hardness of restricted exact cover and polynomial-time linear programming rest on the written argument.

A separate exact rational program finds payments or rank certificates. No theorem depends on it.

\lead{Contributions.}
Joshua Nunley directed the research. OpenAI Codex (GPT-6) contributed extensively to the mathematical arguments, literature review, manuscript, Lean proofs and verification. Claude (Anthropic) formalized the parts added to the companion after version 1.0.0 in Lean (19 of 62 modules), working from the written proofs by Codex, which also wrote the remaining modules. The Lean proofs of strong subadditivity and the minorant lemma, which the text cites, come from that formalization. Model review is separate from human checking.

\end{document}